\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Sharp asymptotics and two-cycle rigidity for relatively inexact gradient descent},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\R}{\mathbb R}
\title{Sharp asymptotics and two-cycle rigidity for relatively inexact gradient descent}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study gradient descent on smooth convex functions with relative
gradient error at most \(\delta\). Let \(g_1,\ldots,g_N\) be the true
gradients at the first \(N\) updated iterates. For unit smoothness,
let \(M_N\) be the infimum
of the initial objective gap over trajectories on which all these
norms are at least one. For every fixed \(0<\delta<1\) and
\(0<h<2/(1+\delta)\), we prove \(M_N=ND+O_{h,\delta}(1)\) with an
explicit positive coefficient \(D\). This establishes the conjectured
fixed-step limit throughout the range where an alternating gradient
sequence improves on a constant one. Throughout the admissible range,
every trajectory with these gradient norms at least one and initial
gap at most \(ND+K\), \(K\ge0\), satisfies
\(\sum_{k=0}^{N-2}\norm{g_{k+2}-g_k}^2\le C_{h,\delta}(1+K)\),
independently of the dimension. The proof controls a signed endpoint
term by choosing where to start summation. Interpolation at three
consecutive iterates then converts the remaining slack into a bound
on two-step gradient variation. The same slack controls the deviations
of consecutive gradient cosines from an explicit value.
\end{abstract}


\section{Introduction}

A relative error in the gradient can slow descent in two distinct ways.
An underestimate along a fixed direction reduces the distance travelled
at each step. For larger stepsizes, an error in a direction of positive
curvature can instead sustain an oscillation. The oscillating component
contributes to the gradient norm even when its contribution to the
objective is the same at every iterate. This raises two questions.
How long can the gradient norm stay above a prescribed tolerance for a
given initial objective gap? To what extent must trajectories close to
this limit reproduce the oscillation?

\subsection{Problem and main result}

Fix
\[
  0<\delta<1,\qquad 0<h<\frac{2}{1+\delta},\qquad
  r=\frac{2}{h}-1>\delta .
\]
Let \(E\) be a finite-dimensional real Euclidean space and let
\(f:E\to\R\) be convex and differentiable with \(1\)-Lipschitz gradient
and attained minimum \(f^*=\min_E f\). For \(N\ge1\) write
\(g_k=\nabla f(x_k)\), \(0\le k\le N\), and consider
\begin{equation}\label{eq:update}
  x_{k+1}=x_k-h(g_k+e_k),\qquad
  \norm{e_k}\le\delta\norm{g_k},\qquad 0\le k<N .
\end{equation}
The errors may be chosen arbitrarily subject to these inequalities.
Call a trajectory \emph{normalized} if
\begin{equation}\label{eq:normal}
  \min_{1\le k\le N}\norm{g_k}\ge1 .
\end{equation}
In particular, \(g_0\) is excluded from the minimum in~\eqref{eq:normal}.
Define \(M_N\) as
the infimum of \(f(x_0)-f^*\) over all normalized trajectories, allowing
both \(E\) and \(f\) to vary. Set
\begin{equation}\label{eq:D}
  D=h\min_{0\le u\le\delta^2/r^2}
  \left\{1-u-\sqrt{(1-u)(\delta^2-r^2u)}\right\}.
\end{equation}
Here \(u\) is the squared norm of the alternating component of a unit
gradient in the construction of Section~\ref{sec:construction}.

\begin{theorem}\label{thm:main}
For every fixed pair \((h,\delta)\) as above, there are an integer
\(m\ge1\) and a constant \(C_{h,\delta}>0\) such that, for every \(N\ge1\),
\begin{equation}\label{eq:main}
  (N-m)D\le M_N\le ND+\tfrac12 .
\end{equation}
Moreover, if a normalized trajectory satisfies
\(f(x_0)-f^*\le ND+K\) for some \(K\ge0\), then
\begin{equation}\label{eq:rigidity}
  \sum_{k=0}^{N-2}\norm{g_{k+2}-g_k}^2\le C_{h,\delta}(1+K).
\end{equation}
Both constants depend only on \(h,\delta\). Empty sums are zero.
\end{theorem}

As shown in Lemma~\ref{lem:scalar}, \(D\) is positive and has the explicit form
\begin{equation}\label{eq:explicit}
  D=
  \begin{cases}
    h(1-\delta), & r^2\ge 2\delta-\delta^2,\\[3pt]
    \displaystyle\frac{1+\sqrt{1-r^2}}{1+r}
      \left(1-\frac{\delta^2}{r^2}\right), & r^2<2\delta-\delta^2 .
  \end{cases}
\end{equation}
We call the second range the \emph{oscillatory regime}. It is equivalent to
\[
  h_L^\infty(\delta):=\frac{2}{1+\sqrt{2\delta-\delta^2}}
       < h < \frac{2}{1+\delta}.
\]
In this regime, the gradients in the example giving the upper bound
in~\eqref{eq:main} alternate between two distinct vectors. Their
one-step differences have squared norms summing to a positive multiple
of \(N\). Estimate~\eqref{eq:rigidity} bounds the sum of squared
increments along the even and odd subsequences for \emph{every}
near-extremal trajectory. For any \(\varepsilon>0\), at most
\(C_{h,\delta}(1+K)/\varepsilon^2\) indices can have
\(\norm{g_{k+2}-g_k}>\varepsilon\). This is the sense of two-cycle
rigidity used here. Corollary~\ref{cor:angles} also quantifies the
separation of successive gradient directions in terms of the unique
minimizer in~\eqref{eq:D}.

\subsection{Worst-case normalization and prior work}

For smoothness bound \(L>0\), step \(h/L\) and initial gap at most
\(\Delta>0\), let \(C_N(h,\delta)\) be the supremum of
\(\min_{1\le i\le N}\norm{g_i}^2/(L\Delta)\), as in~\cite{evidence}.
Then
\begin{equation}\label{eq:reciprocal}
  C_N(h,\delta)=\frac{1}{M_N},\qquad
  N C_N(h,\delta)=\frac{1}{D}+O_{h,\delta}(N^{-1}).
\end{equation}
Indeed, the reversible change
\[
  \widetilde f(x)=\Delta^{-1} f\bigl(\sqrt{\Delta/L}\,x\bigr),\quad
  \widetilde x_i=\sqrt{L/\Delta}\,x_i,\quad
  \widetilde e_i=e_i/\sqrt{L\Delta}
\]
reduces the supremum to \(L=\Delta=1\). In the unit-smooth model put
\(G=f(x_0)-f^*\) and \(p=\min_{1\le i\le N}\norm{g_i}^2\).
Descent and the smoothness bound at \(x_N-g_N\) give \(G\ge p/2\)
by Lemma~\ref{lem:basic} below. Instances with \(p>0\) exist by
Proposition~\ref{prop:example}. For \(a>0\), the transformation
\[
  f\mapsto a^2 f(\,\cdot\,/a),\qquad x_i\mapsto ax_i,\qquad e_i\mapsto ae_i
\]
multiplies \(G\) and \(p\) by \(a^2\) and preserves~\eqref{eq:update}.
Scaling to \(G=1\) or \(p=1\) gives \(C_N=\sup_{p>0}p/G\) and
\(M_N=\inf_{p>0}G/p\), respectively. The asymptotic estimate
in~\eqref{eq:reciprocal} follows from~\eqref{eq:main}.

Vernimmen and Glineur~\cite[Theorems 3.1 and 3.2]{vg} obtained matching
bounds for \(0<h<3/[2(1+\delta)]\), giving
\(M_N=Nh(1-\delta)+1/2\). Their Huber example has constant gradient
along the trajectory. Zhao~\cite{zhao} solved the intermediate one-step
problem using a quadratic plus a Huber function and a certificate
based on completing a square.

The anonymous Evidence Press manuscript~\cite[Theorem 1]{evidence}
gives a finite-horizon characterization of \(C_N\) for \(N\ge2\).
Its Proposition~3 gives the alternating construction used here.
In the oscillatory regime write
\[
  v=h-2\sqrt{h-1},\qquad B_1=h^2\delta^2+(h-1)(2-h).
\]
The coefficient in~\eqref{eq:explicit} then equals
\(\Phi(h,\delta)=((2-h)^2-h^2\delta^2)/(2v)\) in~\cite{evidence}.
Theorem~5 of that manuscript bounds \(M_N-N\Phi\) independently of
\(N\) under either of the conditions
\[
  \text{(S)}\quad B_1<v,\qquad
  \text{(U)}\quad v\le B_1<h\delta\ \text{ and }\ (2-h)v>B_1^2,
\]
for \(N\ge2\) in case (S) and for sufficiently large \(N\) in case (U).
For instance, \(\delta=1/10\) and \(h=3/2\) lie in the oscillatory
regime with \(B_1=109/400>h\delta>v\), outside both cases.
Theorem~\ref{thm:main} removes these parameter restrictions.
Thus~\eqref{eq:reciprocal} proves the fixed-step assertion
of~\cite[Conjecture 7]{evidence}. The other assertions there concern
thresholds and minimizing steps that vary with the horizon.

Fakhry~\cite[Appendix B.1]{fakhry} uses an alternating example and
a related one-step inequality at selected stepsizes for
\(\delta=1/4\) and \(1/2\). We give the precise correspondence after
Lemma~\ref{lem:identity}. Our proof retains the nonnegative terms in
the one-step inequality. Their sum controls the variation in
\eqref{eq:rigidity} even when the coefficient of
\(\norm{g_k-g_{k+1}}^2\) vanishes. Two arguments are needed to obtain
this control. First, among a fixed number of initial iterates, we choose
one with smallest gradient norm. We use ordinary descent up to that
point and the sharp estimate thereafter. Second, in
Section~\ref{sec:rigidity} we combine interpolation on two adjacent
steps with interpolation between their endpoints. This produces a
telescoping difference of squared norms of gradient averages.

\section{The step cost and an alternating trajectory}\label{sec:construction}

The scalar minimization and the estimate for an arbitrary step use
the same square completion. Define
\begin{equation}\label{eq:t}
  t=
  \begin{cases}
    \delta, & r^2\ge 2\delta-\delta^2,\\
    1-\sqrt{1-r^2}, & r^2<2\delta-\delta^2,
  \end{cases}
  \qquad
  \alpha=1-t,\qquad \beta=r^2-t(2-t).
\end{equation}
In the second case, \(r^2<1\) and \(\sqrt{1-r^2}>1-\delta\).
Thus \(0<t\le\delta<r\), \(\alpha>0\) and \(\beta\ge0\).
The coefficient \(\beta\) vanishes throughout the oscillatory regime
and at its lower stepsize boundary.

\begin{lemma}\label{lem:scalar}
The unique minimizer in~\eqref{eq:D} and the minimum cost are given by
\begin{equation}\label{eq:min}
  u_*=\frac{\delta^2-t^2}{r^2-t^2},\qquad
  D=h\left(1-\frac{t}{2}-\frac{\delta^2}{2t}\right)>0 .
\end{equation}
In particular, \eqref{eq:explicit} holds.
\end{lemma}

\begin{proof}
For \(0\le u\le\delta^2/r^2\), let \(a=\sqrt{1-u}\) and
\(b=\sqrt{\delta^2-r^2u}\). Expansion gives
\[
  a^2-ab=1-\frac{t}{2}-\frac{\delta^2}{2t}
          +\frac{(ta-b)^2+\beta u}{2t}.
\]
The equation \(b=ta\) has the unique solution \(u=u_*\), which belongs
to \([0,\delta^2/r^2)\) since \(r>\delta\) and \(t>0\).
At this point \(\beta u_*=0\), as either \(t=\delta\) or \(\beta=0\).
This proves the minimizing formula. When \(t=\delta\), it gives
\(D=h(1-\delta)>0\). Otherwise
\[
  \frac{D}{h}=\frac{r^2-\delta^2}{2t}>0,\qquad
  \frac{r^2}{t}=2-t=1+\sqrt{1-r^2}.
\]
Using \(h=2/(1+r)\) yields~\eqref{eq:explicit}.
\end{proof}

\begin{proposition}\label{prop:example}
For every \(N\ge1\) there is a trajectory in \(\R^2\) with all
gradient norms equal to one, objective decrease \(D\) at each step,
and final gap \(1/2\).
\end{proposition}

\begin{proof}
Take \(a=\sqrt{1-u_*}\) and \(b=ta\). In the oscillatory regime
\(ht=h-2\sqrt{h-1}=v\) and \(hr=2-h\), so
\[
  D=\frac{(2-h)^2-h^2\delta^2}{2v},\qquad
  \frac{u_*}{1-u_*}=\frac{h^2\delta^2-v^2}{(2-h)^2-h^2\delta^2}.
\]
Thus \(1-u_*\) and \(u_*\) are precisely the squared components
in~\cite[Proposition 3]{evidence}. For \(u_*=0\) the construction
reduces to the Huber example of~\cite{vg}.

On \(\R^2\) define
\[
  f(s,\xi)=H_a(s)+\tfrac12\xi^2,\qquad
  H_a(s)=
  \begin{cases}
    s^2/2,& |s|\le a,\\
    a|s|-a^2/2,& |s|>a .
  \end{cases}
\]
The derivative of \(H_a\) is projection onto \([-a,a]\), hence
nondecreasing and \(1\)-Lipschitz. It follows coordinatewise that \(f\)
is convex and differentiable with \(1\)-Lipschitz gradient. Its
minimum is zero at the origin. Set
\[
  x_k=\bigl(a+(N-k)h(a-b),\,(-1)^k\sqrt{u_*}\bigr),\qquad
  e_k=\bigl(-b,\,(-1)^k r\sqrt{u_*}\bigr)
\]
for \(0\le k\le N\) and \(0\le k<N\), respectively.
Since \(a>b\), the first coordinate stays at least \(a\). Hence
\(g_k=(a,(-1)^k\sqrt{u_*})\), \(\norm{g_k}=1\), and
\(\norm{e_k}^2=b^2+r^2u_*=\delta^2\).
The first coordinate decreases by \(h(a-b)\) and the second changes
sign under~\eqref{eq:update} because \(h(1+r)=2\).
Only the first coordinate contributes to the objective decrease,
which equals \(ha(a-b)=D\). Finally,
\(f(x_N)=(a^2+u_*)/2=1/2\).
\end{proof}

Summing the decreases gives the upper bound in~\eqref{eq:main}.
The example also satisfies \(\norm{g_k-g_{k+1}}^2=4u_*\) at every
step. This precludes replacing the two-step differences
in~\eqref{eq:rigidity} by one-step differences when \(u_*>0\).

\section{A one-step identity with nonnegative remainders}

For a trajectory of~\eqref{eq:update}, write
\[
  f_k=f(x_k),\qquad n_k=\norm{g_k}^2,\qquad
  y_k=x_k-g_k,\qquad F_k=f_k-\tfrac12 n_k.
\]
We first record the necessary smooth convex interpolation inequalities
in these variables, together with a descent estimate valid for every
admissible step. We include the short argument for completeness.
For general interpolation results see~\cite{thg}.

\begin{lemma}\label{lem:basic}
For all \(0\le i,j\le N\),
\begin{equation}\label{eq:interp}
  \ip{g_j}{y_i-y_j}\le F_i-F_j\le\ip{g_i}{y_i-y_j}.
\end{equation}
Moreover, \(f_i-f^*\ge n_i/2\) for \(0\le i\le N\), and
\begin{equation}\label{eq:descent}
  f_k-f_{k+1}\ge\eta n_k,\qquad
  \eta=h\left(\frac{1}{1+\delta}-\frac h2\right)(1-\delta)^2>0,
  \qquad 0\le k<N .
\end{equation}
\end{lemma}

\begin{proof}
For a differentiable function \(\phi\) with \(1\)-Lipschitz gradient,
integration along a segment gives
\begin{align*}
  \phi(x+v)-\phi(x)-\ip{\nabla\phi(x)}{v}
  &=\int_0^1\ip{\nabla\phi(x+sv)-\nabla\phi(x)}{v}\,ds\\
  &\le\tfrac12\norm{v}^2 .
\end{align*}
Taking \(\phi=f\), \(x=x_i\) and \(v=-g_i\) gives the gap bound.
Now take \(\phi(x)=f(x)-\ip{g_j}{x}\). Convexity and stationarity
give a minimum at \(x_j\), so
\[
  \phi(x_j)\le\phi(x_i-\nabla\phi(x_i))
      \le\phi(x_i)-\tfrac12\norm{g_i-g_j}^2 .
\]
Expanding yields the lower inequality in~\eqref{eq:interp}.
Interchanging \(i\) and \(j\) gives the upper inequality.

For \(p_k=g_k+e_k\) we have
\begin{align*}
  2\ip{g_k}{p_k}
     &=\norm{p_k}^2+n_k-\norm{e_k}^2\\
     &\ge\norm{p_k}^2+(1-\delta^2)n_k
       \ge\frac{2}{1+\delta}\norm{p_k}^2 ,
\end{align*}
where the last step uses \(\norm{p_k}\le(1+\delta)\norm{g_k}\).
The segment bound with \(v=-hp_k\) now gives
\[
  f_k-f_{k+1}\ge h\left(\frac{1}{1+\delta}-\frac h2\right)\norm{p_k}^2 .
\]
The coefficient is positive and \(\norm{p_k}\ge(1-\delta)\norm{g_k}\),
which proves~\eqref{eq:descent}.
\end{proof}

To recover the sharp cost \(D\), decompose each pair of gradients
into its average and half-difference,
\[
  z_k=\tfrac12(g_k+g_{k+1}),\qquad w_k=\tfrac12(g_k-g_{k+1}).
\]
In Proposition~\ref{prop:example}, the error is exactly \(-tz_k+rw_k\).
For a general trajectory let \(q_k=e_k+tz_k-rw_k\). By the update,
\begin{equation}\label{eq:d}
  d_k:=\frac{y_k-y_{k+1}}{h}
     = z_k+e_k-rw_k=\alpha z_k+q_k.
\end{equation}
Introduce the quantities
\begin{equation}\label{eq:slacks}
  c_k=\ip{w_k}{d_k},\quad
  s_k=\frac{F_k-F_{k+1}}{h}-\ip{g_{k+1}}{d_k},\quad
  \ell_k=\delta^2 n_k-\norm{e_k}^2 .
\end{equation}
By~\eqref{eq:interp}, \(0\le s_k\le 2c_k\). The error bound implies
\(\ell_k\ge0\).

\begin{lemma}\label{lem:identity}
Let
\[
  \lambda=\frac rt-1>0,\qquad A=\frac{(1-t)(t+r)}{2t(1+r)}>0
\]
and define the nonnegative remainder
\begin{equation}\label{eq:R}
  R_k=s_k+\lambda c_k+
  \frac{\norm{q_k}^2+\ell_k+\beta\norm{w_k}^2}{2t}.
\end{equation}
For each \(0\le k<N\),
\begin{equation}\label{eq:identity}
  f_k-f_{k+1}=D n_k-A(n_k-n_{k+1})+hR_k .
\end{equation}
\end{lemma}

\begin{proof}
Suppress the step index on \(z,w,d,e,q\). Since \(g_{k+1}=z-w\)
and \(1+\lambda=r/t\), we have
\[
  \frac{F_k-F_{k+1}}h
    =s_k+\lambda c_k+\ip{z-(r/t)w}{d}.
\]
Using \(d=z+e-rw\) and expanding the square of \(q=e+tz-rw\) yields
\begin{align*}
  \ip{z-(r/t)w}{d}
    &=\frac{\norm{q}^2-\norm{e}^2}{2t}
      +\left(1-\frac t2\right)\norm{z}^2
      +\frac{r^2}{2t}\norm{w}^2-\frac rt\ip{z}{w}.
\end{align*}
Substitute \(-\norm{e}^2=\ell_k-\delta^2n_k\) and
\(\norm{z}^2=n_k-2\ip{z}{w}-\norm{w}^2\). The formulas
for \(D\) and \(\beta\) in~\eqref{eq:min} and~\eqref{eq:t} give
\[
  \frac{F_k-F_{k+1}}h
     =\frac Dh n_k-\left(2-t+\frac rt\right)\ip{z}{w}+R_k .
\]
Finally \(4\ip{z}{w}=n_k-n_{k+1}\). Passing from \(F\) to \(f\)
gives~\eqref{eq:identity} since
\[
  \frac h4\left(2-t+\frac rt\right)-\frac12
    =\frac{(1-t)(t+r)}{2t(1+r)}=A .\qedhere
\]
\end{proof}

To compare with~\cite[Appendix B.1]{fakhry}, denote the root \(t_*\)
there by \(\sigma\) and take \(h=1+\sigma^2\). The respective root
intervals \([0.54517,0.54518]\) and \([0.31593,0.31594]\) for
\(\delta=1/4\) and \(1/2\) imply
\((1-\sigma)^2<h\delta<1-\sigma^2\). Thus
\(t=(1-\sigma)^2/h\), \(r=(1-\sigma^2)/h\), and
\[
  D=\frac{(1-\sigma^2)^2-\delta^2(1+\sigma^2)^2}{2(1-\sigma)^2}
     =c_\delta(\sigma),\qquad A=\frac{\sigma}{1-\sigma}.
\]
Dropping \(hR_k\) in~\eqref{eq:identity} and doubling gives Fakhry's
weights \(2(D-A)\) and \(2A\) on \(n_k\) and \(n_{k+1}\).
We will use the full identity twice, first to bound the initial
gradient and then to estimate the sum of the remainders.

\section{Control of the initial gradient and the accumulated remainders}

Summing~\eqref{eq:identity} from step zero produces the term
\(-A n_0\). Its magnitude need not be small compared with the
contribution \(D n_0\) of the first step. We can move the negative
term to an index \(j\) where \(n_j\) is small relative to the sum of
the first few squared norms. The estimate~\eqref{eq:descent} supplies
a positive contribution for every step before \(j\).

\begin{lemma}\label{lem:prefix}
Set
\begin{equation}\label{eq:m}
  \rho=\min\{\eta,D\},\qquad
  m=\max\{1,\lceil 2A/\rho\rceil\}.
\end{equation}
Every normalized trajectory satisfies
\begin{equation}\label{eq:prefix}
  f_0-f^*\ge (N-m)D+\tfrac{\rho}{2}n_0 .
\end{equation}
\end{lemma}

\begin{proof}
If \(N<m\), then \(f_0-f^*\ge f_0-f_1\ge\eta n_0\), which suffices.
Suppose \(N\ge m\) and choose \(j\) minimizing \(n_j\) over
\(0\le j<m\). Sum~\eqref{eq:descent} for \(k<j\) and
\eqref{eq:identity} for \(j\le k<N\). Dropping \(A n_N\), the
remainders and the final gap gives
\begin{align*}
  f_0-f^*
    &\ge\eta\sum_{k=0}^{j-1}n_k
         +D\sum_{k=j}^{N-1}n_k-A n_j\\
    &\ge(N-m)D+\rho\sum_{k=0}^{m-1}n_k-A n_j.
\end{align*}
Only indices \(m\le k<N\) use the normalization in the second line.
This range is empty for \(N=m\). Since \(n_j\) is at most the average
of \(n_0,\ldots,n_{m-1}\), we have
\[
  \rho\sum_{k=0}^{m-1}n_k-A n_j
    \ge\left(\rho-\frac Am\right)\sum_{k=0}^{m-1}n_k
    \ge\frac{\rho}{2}n_0 .
\]
This proves~\eqref{eq:prefix} without any normalization at \(x_0\).
\end{proof}

Taking the infimum in~\eqref{eq:prefix} proves the lower bound
in~\eqref{eq:main}. For rigidity, we now return to the sum starting
at step zero so that every remainder is included.

\begin{lemma}\label{lem:budget}
Suppose the trajectory is normalized and \(f_0-f^*\le ND+K\) with
\(K\ge0\). Put
\[
  L_0=\frac{2(1+mD)}{\rho},\qquad B=\frac{1+D+AL_0}{h}.
\]
Then \(n_0\le L_0(1+K)\) and
\begin{equation}\label{eq:budget}
  D\sum_{k=1}^{N-1}(n_k-1)+A n_N+h\sum_{k=0}^{N-1}R_k
    \le hB(1+K).
\end{equation}
In particular,
\begin{equation}\label{eq:residual}
  \sum_{k=0}^{N-1} c_k\le\frac{B}{\lambda}(1+K),\qquad
  \sum_{k=0}^{N-1}\bigl(\norm{q_k}^2+\ell_k\bigr)\le 2tB(1+K).
\end{equation}
\end{lemma}

\begin{proof}
Inequality~\eqref{eq:prefix} gives
\(n_0\le 2(K+mD)/\rho\le L_0(1+K)\).
By~\eqref{eq:identity}, the left-hand side of~\eqref{eq:budget} equals
\[
  f_0-f_N-(N-1)D+(A-D)n_0
    \le K+D+A n_0\le hB(1+K).
\]
Each term on the left of~\eqref{eq:budget} is nonnegative by
normalization and Lemma~\ref{lem:identity}. Keeping the indicated
terms in~\eqref{eq:R} yields~\eqref{eq:residual}.
\end{proof}

\section{Two-cycle rigidity}\label{sec:rigidity}

For \(\beta>0\), the last term of~\eqref{eq:R} already gives
\[
  \sum_{k=0}^{N-1}\norm{g_k-g_{k+1}}^2
  \le \frac{8tB}{\beta}(1+K).
\]
To obtain an estimate that also applies when \(\beta=0\), we use
the fact that the interpolation inequalities hold across two steps.
The key quantity is the change in \(z_k\), since
\(2(z_k-z_{k+1})=g_k-g_{k+2}\).

\begin{lemma}\label{lem:three}
For \(0\le k\le N-2\),
\begin{equation}\label{eq:three}
  \frac{\alpha}{8}\norm{g_k-g_{k+2}}^2
    \le\alpha\bigl(\norm{z_k}^2-\norm{z_{k+1}}^2\bigr)
          +2c_k+\frac{2}{\alpha}\norm{q_{k+1}}^2 .
\end{equation}
\end{lemma}

\begin{proof}
Use the lower inequality in~\eqref{eq:interp} on each of the two
steps and the upper inequality between their endpoints. This gives
\[
  \ip{g_{k+1}}{d_k}+\ip{g_{k+2}}{d_{k+1}}
    \le\frac{F_k-F_{k+2}}h
    \le\ip{g_k}{d_k+d_{k+1}}.
\]
Writing \(v_k=g_k-g_{k+2}\) and recalling~\eqref{eq:slacks}, we get
\[
  0\le 2c_k+\ip{v_k}{d_{k+1}} .
\]
Since \(z_k=z_{k+1}+v_k/2\),
\[
  \ip{v_k}{z_{k+1}}
     =\norm{z_k}^2-\norm{z_{k+1}}^2-\tfrac14\norm{v_k}^2 .
\]
Substitute \(d_{k+1}=\alpha z_{k+1}+q_{k+1}\) from~\eqref{eq:d}
and use
\[
  \ip{v_k}{q_{k+1}}
    \le\frac{\alpha}{8}\norm{v_k}^2+\frac{2}{\alpha}\norm{q_{k+1}}^2 .
\]
Moving the remaining squared difference to the left proves~\eqref{eq:three}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:example} and Lemma~\ref{lem:prefix} establish
\eqref{eq:main} with \(m\) given by~\eqref{eq:m}. For \(N=1\),
\eqref{eq:rigidity} is immediate. Suppose \(N\ge2\) and sum the estimate
of Lemma~\ref{lem:three} from \(k=0\) to \(N-2\). The squared norms of the
averages telescope. Discarding the nonpositive final term and
applying~\eqref{eq:residual} yields
\[
  \sum_{k=0}^{N-2}\norm{g_k-g_{k+2}}^2
   \le 8\norm{z_0}^2+
     \left(\frac{16}{\alpha\lambda}+\frac{32t}{\alpha^2}\right)B(1+K).
\]
Lipschitz continuity and~\eqref{eq:update} give
\(\norm{g_1-g_0}\le\norm{x_1-x_0}\le h(1+\delta)\norm{g_0}\).
Consequently,
\[
  \norm{z_0}\le \left(1+\frac{h(1+\delta)}{2}\right)\norm{g_0}.
\]
Using Lemma~\ref{lem:budget} proves~\eqref{eq:rigidity} with
\[
  C_{h,\delta}=
  8\left(1+\frac{h(1+\delta)}{2}\right)^2 L_0
    +\left(\frac{16}{\alpha\lambda}+\frac{32t}{\alpha^2}\right)B .
\]
All denominators are positive for every admissible pair, including
the transition \(r^2=2\delta-\delta^2\).
\end{proof}

\subsection{The angle between consecutive gradients}

Every exact two-cycle has zero two-step variation, whatever the angle
between its two vectors. In Proposition~\ref{prop:example} the cosine
of this angle is \(a^2-u_*=1-2u_*\). The error constraint and the
remainder estimate force the same value in mean square along
near-extremal trajectories.

\begin{corollary}\label{cor:angles}
Under the hypotheses of Lemma~\ref{lem:budget}, put
\(p_k=g_k/\norm{g_k}\) for \(0\le k\le N\).
There is a constant \(C'_{h,\delta}\) depending only on \(h,\delta\)
such that
\begin{equation}\label{eq:angle}
  \sum_{k=0}^{N-1}
    \bigl(\ip{p_k}{p_{k+1}}-(1-2u_*)\bigr)^2
    \le C'_{h,\delta}(1+K).
\end{equation}
\end{corollary}

\begin{proof}
If \(g_0=0\), then \(e_0=0\) and \(g_1=0\), contradicting
normalization. Thus all \(p_k\) are defined. Write
\(a_k=\norm{g_k-p_k}=|\sqrt{n_k}-1|\). Since
\(a_k^2\le |n_k-1|\), Lemma~\ref{lem:budget} gives
\begin{equation}\label{eq:unit}
  \sum_{k=0}^N a_k^2
    \le n_0+1+\sum_{k=1}^{N-1}(n_k-1)+n_N
    \le \bigl(L_0+1+hB/D+hB/A\bigr)(1+K).
\end{equation}
Let \(\widehat z_k=(p_k+p_{k+1})/2\),
\(\widehat w_k=(p_k-p_{k+1})/2\) and
\(b_k=\norm{r\widehat w_k-t\widehat z_k}\).
The two vectors \(\widehat z_k,\widehat w_k\) are orthogonal and
their squared norms sum to one. Hence \(b_k\le r\) and
\begin{align*}
  b_k^2-\delta^2
    &=(r^2-t^2)\bigl(\norm{\widehat w_k}^2-u_*\bigr)\\
    &=\tfrac12(r^2-t^2)\bigl(1-2u_*-\ip{p_k}{p_{k+1}}\bigr).
\end{align*}
To estimate \(b_k\), use \(rw_k-tz_k=e_k-q_k\) and
\(0\le\delta\norm{g_k}-\norm{e_k}\le\sqrt{\ell_k}\).
The triangle inequality gives
\[
  |b_k-\delta|
    \le \tfrac{r+t}{2}(a_k+a_{k+1})
       +\norm{q_k}+\sqrt{\ell_k}+\delta a_k .
\]
Squaring and summing, then using~\eqref{eq:unit} and~\eqref{eq:residual},
bounds \(\sum_k(b_k-\delta)^2\) by a constant depending only on
\(h,\delta\) times \(1+K\). Since \(b_k+\delta\le r+\delta\) and
\(r^2-t^2>0\), the formula for \(b_k^2-\delta^2\)
proves~\eqref{eq:angle}.
\end{proof}

For fixed \(K\), the mean squared deviations in~\eqref{eq:rigidity}
and~\eqref{eq:angle} are \(O_{h,\delta,K}(N^{-1})\) as \(N\to\infty\).
In the oscillatory regime \(u_*>0\), so the limiting cosine is strictly
less than one. These estimates describe the local geometry of
near-extremal trajectories. A bound on the sum of squared increments
alone does not imply uniform proximity to one fixed pair of directions
over an arbitrarily long horizon.

\bibliographystyle{plain}
\bibliography{refs}

@misc{evidence,
  author       = {{Anonymous}},
  title        = {Relatively inexact gradient descent: The exact worst case for every horizon and the choice of step},
  howpublished = {Evidence Press, version 0.1.0-candidate},
  year         = {2026},
  note         = {20 December. \href{https://doi.org/10.5281/zenodo.25459820}{doi:10.5281/zenodo.25459820}}
}

@misc{fakhry,
  author       = {Fakhry, Mahmoud},
  title        = {Adaptive stepsizes provably outperform predetermined schedules in relatively inexact gradient descent},
  howpublished = {Preprint, \href{https://hexagonmath.org/pdf/2612.07570v1}{Hexagon 2612.07570v1}},
  year         = {2026}
}

@article{thg,
  author  = {Taylor, Adrien B. and Hendrickx, Julien M. and Glineur, Fran{\c{c}}ois},
  title   = {Smooth strongly convex interpolation and exact worst-case performance of first-order methods},
  journal = {Mathematical Programming},
  volume  = {161},
  pages   = {307--345},
  year    = {2017},
  note    = {\href{https://doi.org/10.1007/s10107-016-1009-3}{doi:10.1007/s10107-016-1009-3}}
}

@article{vg,
  author  = {Vernimmen, Pierre and Glineur, Fran{\c{c}}ois},
  title   = {Worst-case convergence analysis of relatively inexact gradient descent on smooth convex functions},
  journal = {Neurocomputing},
  volume  = {660},
  pages   = {131883},
  year    = {2026},
  note    = {\href{https://doi.org/10.1016/j.neucom.2025.131883}{doi:10.1016/j.neucom.2025.131883}.
             Preprint at \href{https://arxiv.org/abs/2506.17145}{arXiv:2506.17145}}
}

@misc{zhao,
  author       = {Zhao, Jinze},
  title        = {A two-dimensional extremizer for relatively inexact gradient descent},
  howpublished = {Preprint, \href{https://arxiv.org/abs/2610.00156}{arXiv:2610.00156}},
  year         = {2026}
}
\end{document}